%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}
\input{preamble}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{Deterministic volume approximation for graph polytopes on the full cube}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

%% file: preamble.tex
\usepackage{amsmath}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifdefined\ArchiveEdition
  \tagpdfsetup{
    role/new-attribute={aria-banner}{/O /Layout /Placement /Block},
    role/new-attribute={itemize}{/O /List /ListNumbering /Disc},
    role/new-attribute={enumerate}{/O /List /ListNumbering /None}
  }

\fi

%% file: abstract.tex
For every fixed maximum degree we give a deterministic fully
polynomial approximation scheme for the volume cut out by
$x_u+x_v\le1$ on the edges of a graph in the unit cube.
Bencs and Regts obtained such a scheme on a truncated cube and
asked how far the truncation could be relaxed. We reach the full
cube. This also gives a deterministic relative approximation scheme
for counting linear extensions of height-two orders of bounded
comparison degree.

At the endpoint a neighbor can leave a vertex arbitrarily little
room. Coupling by the same quantile controls the displacement of
a whole separating layer even as these intervals shrink.
We use this estimate to prove zero-freeness and compute local
integrals by refining only undecided comparisons. The weighted
algorithm also handles logarithmically many overlapping linear
budgets with nonnegative coefficients, each with a linear number
of private variables.

%% file: manuscript.tex
\section{What happens at the edge of the cube?}

Two edges meet at a vertex. Each cuts a square in half.
How much of the unit cube survives both cuts?
For the path $a$--$x$--$b$, fixing $x$ leaves both endpoints in
$[0,1-x]$. Thus
\[
  \Pr(a+x\le 1,\ x+b\le 1)=\int_0^1(1-x)^2\,dx=\tfrac13 .
\]
Treating the cuts independently gives $1/4$. On $k$ disjoint
paths the multiplicative discrepancy would be $(4/3)^k$.
We seek relative accuracy even when the surviving volume is tiny.

For graphs of maximum degree $\Delta$, consider restricting each
coordinate to $[0,1/2+\delta]$. With this truncation,
Gamarnik and Smedira~\cite{gs} obtain quasipolynomial time for
sufficiently small $\delta$ of order $1/\Delta^2$. Bencs and
Regts~\cite[Theorem~1.1 and Section~5]{br} reach polynomial time
up to $\delta=C/\Delta$ for an absolute constant $C$.
We reach $\delta=1/2$ for every fixed maximum degree $\Delta$.

\input{sections/claim}

\subsection{Couple the intervals, however short}

Reverse the conditioning on the same path. Fix $a,b$ and draw the
middle coordinate. The interval now has length $m=1-\max(a,b)$.
Truncation guarantees length at least $1/2-\delta$. In the full
cube, moving $a$ from $1-2h$ to $1-h$ with $b=0$ halves the
length for every $0<h\le 1/2$. Ratios of lengths can thus
change by a fixed factor under arbitrarily small perturbations.

Instead draw a single uniform $U$ on $[0,1]$ and use it twice.
For two positive lengths $m$ and $m+d$, the two draws differ by
exactly $Ud$.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \draw[very thick] (0,1.35) -- (4.2,1.35) (0,0) -- (7.2,0);
  \foreach \x/\y in {0/0,0/1.35,4.2/1.35,7.2/0}
    \draw (\x,\y) ++(0,-.09) -- ++(0,.18);
  \node[left] at (0,1.35) {$0$};
  \node[left] at (0,0) {$0$};
  \node[above] at (4.2,1.35) {$m$};
  \node[right] at (7.2,0) {$m+d$};
  \fill[accent] (1.4,1.35) circle (2.4pt) (2.4,0) circle (2.4pt);
  \node[above] at (1.4,1.35) {$Um$};
  \node[below] at (2.4,0) {$U(m+d)$};
  \draw[densely dashed] (1.4,1.35) -- (1.4,.62) (2.4,0) -- (2.4,.62)
    (4.2,1.35) -- (4.2,.62) (7.2,0) -- (7.2,.62);
  \draw[<->,thick,accent] (1.4,.65) -- node[above] {$Ud$} (2.4,.65);
  \draw[<->,thick] (4.2,.65) -- node[above] {$d$} (7.2,.65);
\end{tikzpicture}

{\small The same quantile in both intervals, shown at $U=1/3$.
Only a third of the endpoint motion reaches the sample.}
\end{center}

For many neighbors, the change in the limiting endpoint is at most
the largest neighbor displacement. The new draw still saves a
factor $U$. The useful identity is $\mathbb E U^p=1/(p+1)$.
For the unit cuts, writing $D_j=\|X_j-X'_j\|_p$, a fresh common draw
therefore gives
\[
 (D_i^{\rm new})^p\le
 \frac{1}{p+1}\sum_{j\sim i} D_j^p
 \le\frac{\Delta}{p+1}\max_{j\sim i}D_j^p .
\]
Choosing $p=2\Delta$ makes the last coefficient smaller than one.
The bound controls the largest of the individual norms, even
when every vertex moves. The running-time constants depend on the
degree bound and the positive threshold floor and can be very large.

\subsection{Why a whole layer matters}

A single distant change has little effect on a center vertex.
There may be exponentially many vertices at that distance. Summing
a separate estimate for each can erase the gain. Instead we couple
two laws on the entire layer and propagate a maximum inward.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \draw[densely dashed,rounded corners] (5.48,-1.55) rectangle (6.12,1.55);
  \foreach \j in {-1,1}{
    \draw (0,0)--(2.9,\j*.94);
    \foreach \k in {-.38,.38}{
      \draw (2.9,\j*.94)--(5.8,{\j*.94+\k});
      \draw[dotted,thick] (5.8,{\j*.94+\k})--(7.3,{\j*.94+\k});
      \fill[accent] (5.8,{\j*.94+\k}) circle (2.7pt);
    }
    \draw[fill=white,thick] (2.9,\j*.94) circle (2.7pt);
  }
  \fill (0,0) circle (3pt);
  \draw[thick,->] (5.25,0) -- node[above] {$\lambda$} (3.15,0);
  \draw[thick,->] (2.65,0) -- node[above] {$\lambda$} (.45,0);
  \node at (0,-1.96) {\small center};
  \node at (2.9,-1.96) {\small neighbors};
  \node at (5.8,-1.96) {\small layer};
  \node at (8,-1.96) {\small exterior};
\end{tikzpicture}

{\small The dashed layer separates the center from the exterior.
The inward arrows track the maximum of the individual $L^p$ norms.}
\end{center}

For the unit cuts each inward step discounts the maximum by
$\lambda=(\Delta/(p+1))^{1/p}$. The proof uses a slightly larger
rational factor and handles weights. The estimate for a center
test above a fixed threshold decays with the distance to the
layer. This inward estimate is independent of the layer size.
We still bound that size when we turn complex perturbations into
positive laws.

How can a real coupling help evaluate a volume deterministically?
We interpolate from an integral that factors. To take its logarithm
safely we must exclude complex zeros near the interpolation path.
Theorem~\ref{thm:stability} compares a complex perturbation with
the real law. On the separating layer each real projection of
the small perturbation gives a comparison of positive laws.
Inside that layer only a bounded neighborhood remains to check.
Theorem~\ref{thm:integration} then computes enough coefficients.
It refines binary digits only for comparisons still undecided.
Giving every coordinate the worst precision would lose polynomial time.

For permissive finite spin systems, Chen et al.~\cite[Theorem~4]{chen}
derive counting algorithms from coupling independence under
a marginal bound. Shao and Shi~\cite{shao} transfer couplings
on separators to zero-freeness for the Potts model.
Here the conditional intervals can shrink without a uniform
lower bound on their lengths. We use polynomial interpolation
as in Barvinok~\cite{barvinok} and the connected-support principle
of Patel and Regts~\cite{pr}.

\subsection{Two consequences}
With all caps and thresholds one, reflect the coordinates of the
upper elements in a height-two order by $x_v\mapsto 1-x_v$.
The edge constraints become precedence constraints. Except on ties,
each ordering of the coordinates occupies volume $1/n!$.
Multiplying the volume estimate by $n!$ therefore estimates the number
of linear extensions with the same relative guarantee, provided each
element has only a bounded number of comparisons. Huber~\cite{huber}
gives a randomized scheme for this counting problem.

A single edge can also represent many inequalities. For example,
give it $k$ private coordinates $u_\ell$ in the unit interval and impose
\[
      x_i+x_j+\frac{1}{k}\sum_{\ell=1}^k u_\ell\le\tfrac32 .
\]
At a fixed endpoint sum, integrating out the $u_\ell$ gives a weight
that falls from one to zero. Its transition becomes arbitrarily
steep as $k$ grows. We allow products of such weights and positive
nonincreasing step densities at vertices. We give the
precise reserve condition for private coordinates. Only the degree
of the graph on the original vertices is bounded.

\subsection{When several inequalities each touch every vertex}
On the original graph polytope we can impose $q$ overlapping budgets of arbitrary strength.
Each has the form
\[
        \sum_i a_{ji}x_i+\sum_{\ell=1}^{p_j} u_{j\ell}\le 1,
        \qquad a_{ji},u_{j\ell}\ge 0 .
\]
The $u_{j\ell}$ are private to their own budget. If each $p_j$ is
at least a fixed positive fraction of the number of vertices, the
extra cost is singly exponential in $q$. Even logarithmically many
such budgets preserve polynomial time. They may cut away almost
all of the original volume. The private variables must already
belong to the input. Adding them would change the volume.

Integrating out the private variables gives the exact factor
\[
   \frac{(1-\sum_i a_{ji}x_i)_+^{p_j}}{p_j!}
   \quad\text{for budget }j .
\]
Disjoint private blocks give a product of such factors even when
every original variable occurs in every sum. The powers smooth
the cutoff. Without them our proof of Theorem~\ref{thm:budgets}
would lose its error guarantee.

The next step is a change of measure. Real exponential weights on the
vertices can move all the sums close to the values that contribute
most. In logarithmic coordinates a single variance inequality
controls the error in every direction. We can then recover the
remaining factor by polynomial interpolation using only positive
real weights.

For a cube cut by a fixed number of nondecreasing separable convex constraints,
Gunluk~\cite[Theorem~1.3]{gunluk} obtains a polynomial scheme
without private variables. Our global budgets can be logarithmic
in number and act on a graph polytope. Each needs its own block
of private coordinates. The two guarantees cover different inputs.

\input{sections/proof}

\section*{AI methodology}
The author directed the research and contributed ideas that shaped
the proof strategy. AI systems developed the proofs, drafted the
paper and compared prior work. Separate AI readings tested the
induction, small caps and bit costs. This independent project has
no external peer review or formal verification.

%% file: sections/claim.tex
\begin{statementblock}{Theorem}{volume}{Volume of a graph polytope}

Fix a maximum degree \(\Delta\ge1\) and rational \(0<\tau\le1/2\). Let \(G\) be any simple graph of maximum degree at most \(\Delta\) on \(n\ge1\) vertices, with rational caps \(0<b_v\le1\) and rational thresholds \(c_{uv}\ge2\tau\). Consider

\[ P(G,b,c)=\{x\in\prod_v[0,b_v]: x_u+x_v\le c_{uv}\ (uv\in E)\}.\]

The volume admits a deterministic fully polynomial relative approximation scheme. For \(0<\varepsilon\le1/2\) the output is a positive binary rational within relative error \(\varepsilon\). Bit cost is polynomial in the binary input length and \(1/\varepsilon\) with constants depending only on \(\Delta,\tau\). There is no width or girth assumption. All caps and thresholds may equal one.

\prooflink{volume}{Proof}\end{statementblock}

%% file: sections/proof.tex
\section{From real motion to complex stability}\label{sec:1}

We need the gain from a common uniform draw even after pinning some vertices and weighting others. Two complications enter. A weight changes a uniform draw into a quantile, and a small absolute change in probability may swamp a rare event. We first extend the displacement estimate to quantiles. We then use it only for thresholds high enough to give a relative estimate, recovering the smaller thresholds by conditioning.

\subsection{The class of integrals}\label{the-class-of-integrals}

\begin{statementblock}{Theorem}{stability}{Stability}

Let \(G\) be a finite simple graph with maximum degree at most \(\Delta\ge1\). Give \(x_i\in[0,b_i]\), \(0<b_i\le1\), a positive integrable nonincreasing weight \(w_i\). Integrate \(\prod_i w_i(x_i)\prod_{ij\in E}K_{ij}(x_i,x_j)\) on this box. An edge may carry either or both of the following factors.

\begin{itemize}
\tightlist
\item
  A closed downward constraint. Decreasing either coordinate preserves feasibility. Its allowed upper endpoint at \(i\) given \(x_j\) is \(L_{ij}\)-Lipschitz, and likewise in the other direction.
\item
  A weight \(g_{ij}(x_i+x_j)\), where \(g_{ij}\) is nonincreasing, nonnegative, log-concave and equals one at zero. It can vanish. On such an edge take both directed Lipschitz bounds at least one.
\end{itemize}

Here \(K_{ij}\) is the product of the indicated factors, using the indicator of a constraint. For fixed \(0<t_0,c\le1\), assume \(g_{ij}(2t_0)\ge c\) for every profile and require every hard constraint to hold when both arguments are at most \(t_0\) in their box. For hard constraints assume the axes are feasible and the allowed endpoint is positive at interior values of the opposite coordinate. For fixed integer \(p\ge1\), \(0<\lambda<1\), \(R\ge1\) and numbers \(1\le d_i\le R\), assume

\[             \sum_{j\sim i}(L_{ij}d_j/d_i)^p\le(p+1)\lambda^p. \tag{1}\]

There is an effective \(a>0\) depending only on \(\Delta,t_0,c,p,\lambda,R\) such that the integral stays nonzero when each site and edge weight is multiplied by its own \(1+f\) with \(f\) complex Borel and \(|f|\le a\). The conclusion holds under all reductions to positive caps, including feasible pins leaving a positive integral. Relative to the normalized real density, one-site densities have error at most the constant \(\beta\) defined below.

\end{statementblock}

\begin{namedproof}{Theorem}{stability}{Proof}

For \(x_i+x_j\le c_{ij}\) with \(c_{ij}\ge2\tau\) first clip caps to the smallest incident threshold if it is smaller, since all variables are nonnegative. The endpoint \(\min(b_i,c_{ij}-x_j)\) is 1-Lipschitz and both axes are feasible. Take \(t_0=\tau\), \(c=1\), \(d_i=1\), \(p=2\Delta\) and \(\lambda=1-1/(4\Delta)\). Condition (1) follows from \(\lambda^p\ge1/2\). The same choices of \(d_i,p,\lambda\) work for all graphs having only weights of sums.

For the proof only, clip each cap further to the positive support endpoint of every incident profile. Vanishing slices contribute nothing. A fixed neighbor contributes a nonincreasing unary weight on its remaining positive interval. Absorb it into \(w_i\) and retain its multiplier in the vacated edge slot. This operation preserves (1) on the remaining graph. Endpoints of measure zero can be ignored throughout.

\subsection{Why the same uniform draw works}\label{why-the-same-uniform-draw-works}

Write \(D=\max_{j\sim i}L_{ij}|x_j-x'_j|\) for two neighbor lists with positive conditional mass. The conditional \(U\)-quantiles at \(i\) differ by at most \(UD\). Write the first conditional density up to normalization as \(w_i(x)G(x)\), where \(G\) includes the incident hard cutoffs and profiles with neighbors fixed. Extend the profiles by one to the left of zero, preserving log concavity, and regard negative arguments as feasible for the hard cutoffs. Keep the site cap fixed.

The density \(w_i(x)G(x-D)\) has quantiles at least as large as the second conditional law. Its cutoff is at least the second cutoff and each translated profile has a nondecreasing ratio to the corresponding second profile on their common support. This follows by taking differences of the concave logarithm. After normalization the densities therefore cross at most once, from smaller to larger.

How far can this translation move a quantile? Resolve both \(w_i\) and \(G\) into indicators of their superlevel intervals by integrating over the levels. The intersection, clipped to the site interval, has length \(m\) before the translation and \(m'\) afterwards, with \(m\le m'\le m+D\). For every \(y\ge0\),

\[    \min(y+UD,m')-\min(y,m)\ \ge\ U(m'-m).\]

Indeed the gain is at least \(\min(UD,m'-m)\), whether \(m\le y\) or \(m>y\). If the old mass through \(y\) was \(U\) times its total, integrating shows that the new mass through \(y+UD\) is at least \(U\) times its new total. Exchanging the lists proves the bound.

\subsection{How much can a whole boundary move?}\label{how-much-can-a-whole-boundary-move}

In a coupling put \(D_i=\|X_i-X'_i\|_p/d_i\). Use the same fresh uniform \(U\) to resample site \(i\) conditionally on all others. Since \(\mathbb E U^p=1/(p+1)\), the quantile bound gives

\[             D_i^{\mathrm{new}}\le\lambda\max_{j\sim i}D_j           \tag{2}\]

by bounding the power of the maximum by the sum in (1). An empty maximum is zero. For fixed neighbor lists and \(y\ge\tau\), a disagreement across \(y\) in either specified direction requires the larger draw to be in \([y,y+D]\). The corresponding conditional density is nonincreasing and integrates to one, so that interval has probability at most \(D/\tau\). Taking the larger of the two one-sided probabilities bounds the difference of the two CDFs.

Pin any set to two random lists with maximum \(D_i\) at most \(D\). Start independently given the pins from the two exact real conditional laws. Sweep all free sites in a fixed order using common uniforms. Both marginals stay correct. After \(l\) sweeps the free maximum is at most \(\max(\lambda D,\lambda^l)\) by (2) and the initial bound one. Thus one chosen free coordinate can be coupled at cost \(\lambda D+\xi\) for arbitrary \(\xi>0\), even if all other free coordinates will be discarded.

Consequently a probability law on any subset whose successive conditional density ratios to the real reference at identical prefix pins are within \(\gamma\le1/2\) of one couples to the real marginal with maximum cost \(4\gamma/(1-\lambda)\). Reveal the subset sequentially. Couple the two real completions under the respective prefixes as above with \(\xi=\gamma\). On the perturbed side transport the next draw by quantile matching to the desired conditional law. This moves the draw at most \(2\gamma\) pointwise. Indeed the real marginal density is nonincreasing by nesting of fibers. The reference mass between corresponding quantiles is at most \(\gamma\) times the reference tail at the perturbed quantile. The tail beyond the larger quantile is at least \(1-\gamma\) times this latter tail. Monotonicity and interval length at most one bound the displacement by \(\gamma/(1-\gamma)\). Thus each new cost is at most \(\lambda D+3\gamma\), proving the claim.

Now pin only the sphere of vertices at graph distance exactly \(r\ge2\) from a site. The interior consists of those at distance strictly less than \(r\). After \(l\) sweeps a free site at distance \(k\) from the pins has \(D_i\le\max(\lambda^kD,\lambda^l)\), using zero for the first term in unreachable components. This follows by (2) since neighboring distances differ by at most one. A neighbor of the center has \(k\ge r-1\). For a center test \(X_i\le y\) with \(y\ge\tau\), the difference of probabilities under the two mixtures of real conditional laws is at most

\[                          2R\lambda^rD/\tau.                    \tag{3}\]

Indeed the bound for the maximum neighbor motion uses (1) without the uniform factor and costs \((p+1)^{1/p}\le2\) extra. Use the update probability bound and let \(l\) grow. This covers an empty sphere too.

\subsection{Close the induction without following zeros}\label{close-the-induction-without-following-zeros}

The order of the argument matters. Starting from smaller systems, we will first obtain densities at one vertex by deleting that vertex. A density estimate controls the mass below a small threshold even if that mass is tiny. For a higher threshold we need a more accurate estimate to make the induction close. Only then do we use the separating layer.

Set \(C=10^4(1+\Delta)^2\) and \(\kappa=1/(10C)\). Fix rational \(0<\tau\le\min(1/2,t_0)\) with \(c^{\tau/t_0}\ge1-\kappa\). On the square through \(\tau\) each edge weight is at least \(1-\kappa\) by log concavity of its profile. For hard constraints alone we can use \(\tau=\min(1/2,t_0)\). Choose \(r\ge2\) so that \(24RC\lambda^r/((1-\lambda)\tau)\le\tau/16\). Put

\[ M=(1+\Delta)^{r+1},\quad \eta=1/(100CM),\quad
 \beta=C\eta,\quad a=\tau\eta/(10^4 M(1+\Delta)).\]

A small probability needs a relative estimate, yet (3) gives only absolute error. We ask (3) to handle thresholds \(y\ge\tau\), called high thresholds. At smaller thresholds we use the density near zero. The low and high estimates have different error tolerances.

Induct on the number of free sites, allowing all cap reductions and pins as above. Besides nonvanishing, require the following bounds. A complex probability is a ratio of integrals. Relative error is the distance of the complex to real ratio from one.

\begin{itemize}
\tightlist
\item
  One-site densities have relative error at most \(\beta\) almost everywhere on their real support and vanish elsewhere.
\item
  For a high threshold the one-site probability of \(X_i\le y\) has relative error at most \(\eta\).
\end{itemize}

The empty system starts the induction. Delete \(i\) and divide the real and complex slice densities at \(x_i=x\) by their respective deleted integrals. Restore incident edges successively as pins on the neighbors. Each step costs the expectation of a function of one neighbor, in a smaller system already containing earlier pins.

First take \(x\le\tau\). Write \(K_{ij}(x,X_j)\) as the integral over \(u\in[0,1]\) of the tests \(u\le K_{ij}(x,X_j)\). Each test is a cap by monotonicity. At least \(1-\kappa\) of the layers include the whole interval through \(\tau\), or the whole site if shorter. The layers with threshold strictly below \(\tau\) contribute at most \(\kappa\Pr(X_j\le\tau)\) to a real expectation of at least \((1-\kappa)\Pr(X_j\le\tau)\). Thus the relative error is at most \(\eta+\beta\kappa/(1-\kappa)\) by the two induction bounds. The edge multiplier adds at most \(a(1+\beta)\). Including the site multiplier and inherited pins, the relative error of this unnormalized slice is at most \(b=6(1+\Delta)\eta\).

This low slice bound holds also in every smaller system. There, for \(0<y<\tau\), write the probability through \(y\) as the probability through \(\tau\) times the ratio of unnormalized masses through \(y\) and \(\tau\). Each mass has relative error at most \(b\), so the product has relative error at most \(\eta+4b\). The bound is independent of how little mass survives.

Now restore edges at arbitrary \(x\) using this last estimate on every layer. With the multipliers, the relative slice error is at most \(v=20(1+\Delta)b\). Both product estimates use \(\prod_j(1+u_j)\le\exp(\sum_j u_j)\) for the error bounds \(u_j\). A real zero slice stays zero. Integration gives a nonzero total, and normalization gives relative density error at most \(2v/(1-v)<\beta\).

\subsection{Project the whole sphere at once}\label{project-the-whole-sphere-at-once}

For a high cap test let \(L\) be the density ratio on the sphere alone. Every prefix satisfies \(|L_{\rm prefix}-1|\le(1+\beta)^M-1<1/2\) by the density bound just proved, then induction under pins. For each unit complex \(\omega\), \(1+\Re(\omega(L-1))\) is a positive probability density relative to the real sphere law. Marginalization preserves this formula. Dividing successive projected prefix densities gives conditional ratios within \(3\beta\) of one, since the preceding complex ratio has modulus at most \(3/2\) and its projection is at least \(1/2\).

Write \(\mu\) for the real sphere law and \(h,H\) for the real and complex probabilities of the center test conditional on sphere values. The error splits as

\[ \underbrace{\int (L-1) h\,d\mu}_{\text{change the layer law}}
 \;+\;
 \underbrace{\int L(H-h)\,d\mu}_{\text{change the interior given the layer}} .\]

Since \(h\) is real, the modulus of the first integral is the supremum over unit \(\omega\) of \(\int \Re(\omega(L-1))h\,d\mu\). This is exactly a comparison between mixtures with positive sphere laws. Apply (3) with \(D=12\beta/(1-\lambda)\) and take the supremum over phases. Replacing the complex sphere by the real sphere for a real conditional center test costs at most \(\tau\eta/16\). In the second integral the exterior factors cancel on conditioning, since every path to the exterior meets the sphere. Restoring the at most \(N=M(1+\Delta)\) multipliers meeting the interior costs at most \(8Na\) in absolute probability. Their product is within \(e^{Na}-1\le2Na\) of one before normalization. The complex sphere has total variation norm below two. The combined absolute error is at most \(\tau\eta/16+16Na\). The real probability is at least \(\tau\) by decreasing density, so the relative error is below \(\eta\). This closes the induction. Only real laws were transported inward. The inward bound (3) has no factor for the size of the layer. The size bound \(M\) enters earlier, to keep the projected density positive.\end{namedproof}

\section{A fully polynomial deterministic scheme}\label{sec:2}

\begin{statementblock}{Theorem}{integration}{Integration}

In the preceding family take fixed rational \(t_0,c,\lambda,R\), fixed integers \(\Delta,p\), rational caps and positive nonincreasing rational step densities given by finite lists. Suppose hard constraints can be tested at rational arguments including endpoints, and profile values there can be computed to additive error \(\xi\) in deterministic time polynomial in input length, argument length and \(1/\xi\). Then the integral has a deterministic relative approximation scheme in bit time polynomial in the input length and \(1/\varepsilon\), for \(0<\varepsilon\le1/2\). Count the cost of each hard test separately if given by an oracle. Condition (1) is a promise and the \(d_i\) need not be supplied. For rational affine inequalities each test takes polynomial bit time. There is no restriction on the number of density pieces beyond their input length.

\end{statementblock}

\begin{namedproof}{Theorem}{integration}{Proof}

Choose fixed rational \(0<\sigma\le\tau\) with \(c^{\sigma/t_0}\ge1-a/8\). Even when both endpoints are low (at most \(\sigma\)), a profile can still couple them. To have a known value at zero we first flatten this small part of the profile. For each edge put

\[ K_0=\min(1,K/(1-a/8)),\quad K_z=K_0+z(K-K_0).\]

Here \(K\) denotes that edge\textquotesingle s weight. On the low square \(K_0=1\). For \(|z|\le2\) we have \(|K_z-K|\le aK\), including at zeros. Thus stability will always be invoked on the original weights.

Activate values above \(\sigma\) at each site by a factor \(z\). Use \(K_z\) on each edge. Divide by the product of low site masses, getting a polynomial \(Z\) with \(Z(0)=1\) and degree at most \(N=n+|E|\). Write \(c_A\) for the coefficient obtained by selecting exactly the labels in \(A\) from the following two lists.

\begin{itemize}
\tightlist
\item
  A vertex label selects the high interval instead of the low one. Its support is the vertex and its neighbors.
\item
  An edge label selects \(K-K_0\) instead of \(K_0\). Its support is the two endpoints.
\end{itemize}

The term contributes \(c_A z^{|A|}\). We have \(|c_A|\le\sigma^{-|A|}\) since each high to low mass ratio is at most \(1/\sigma\). Join labels with intersecting supports. This graph has bounded degree \(B\) depending only on \(\Delta\). Unselected edges between low sites contribute one. Consequently \(c_A\) factors over the connected components of \(A\).

\subsection{A disk around zero}\label{a-disk-around-zero}

Write \(P_U(z)=\sum_{A\subseteq U}c_Az^{|A|}\). For \(r_0=\sigma/(16(B+1)^2)\) each ratio \(P_U/P_{U-v}\) is within \(1/(2(B+1))\) of one for \(|z|\le r_0\). Indeed induct on \(|U|\). Writing \(N[S]\) for the closed neighborhood in the label graph, we have the exact recurrence

\[ P_U-P_{U-v}=\sum_{S} c_S z^{|S|}P_{U\setminus N[S]},\]

where \(S\subseteq U\) runs over connected sets containing \(v\). Indeed the difference selects the connected component containing \(v\), leaving the polynomial outside its closed neighborhood in the label graph. Dividing by \(P_{U-v}\) costs at most \(4^j\) by induction for a component of size \(j\), by deleting at most \((B+1)j\) labels. There are at most \((B+1)^{2j-2}\) choices by a spanning-tree walk, and summing \((B+1)^{2j-2}(4r_0/\sigma)^j\) over \(j\ge1\) gives \(1/(3(B+1)^2)\). In particular \(|P_U|\ge2^{-|U|}\) there.

For \(r_0/2\le s\le1\) take the real weights with activity \(s\), which are still nonincreasing, and original edge factors \(K\). When \(|z-s|\le ar_0/4\) the relative site perturbations are at most \(a/2\) and the edge perturbations at most \(a\). Together with the starting disk this gives nonvanishing at distance at most \(\delta=ar_0/4\) from \([0,1]\).

\subsection{Charge an uncertain comparison to its own bits}\label{charge-an-uncertain-comparison-to-its-own-bits}

To compute \(c_A\), expand each selected edge difference into its two terms. There are at most \(2^{|A|}\) signed integrals involving only \(l\le(1+\Delta)|A|\) sites apiece. Skip empty intervals. Draw each value by quantile under its normalized low or high law. The quantiles are piecewise affine with rational breakpoints by exact summation of the step masses.

For hard edges alone \(K_0=K\) and all edge differences vanish. On dyadic quantile cells of length \(h\), test the two opposite corners with both coordinates low and both high. If the answers agree the test is settled. The probability of disagreement is at most \(2h\) by telescoping the grid sums in each coordinate. Thus the hard case needs only the two endpoint draws.

For general weights, to integrate an edge factor \(H=K\) or \(K_0\), use one extra independent uniform \(V_e\) and test \(V_e\le H(X_i,X_j)\). The product integral is now a probability times the known product of high to low mass ratios.

The draws describe a deterministic calculation. At depth \(j\) each of the three uniforms lies in a dyadic cell of length \(h=2^{-j}\). Bound \(H\) from below at the largest endpoint pair and from above at the smallest pair, with outward errors at most \(h\) by the given additive routine. This needs only a constant multiple of the precision, since \(1-a/8\ge1/2\). Accept if the upper end of the third cell is at most the lower bound. Reject if its lower end exceeds the upper bound. Otherwise refine.

At a fixed endpoint cell pair, the unresolved vertical length is at most the oscillation of \(H\) plus \(4h\). The average oscillation is at most \(2h\) by telescoping the lower and upper grid sums one coordinate at a time, since the exact function is monotone and bounded by one. This uses no monotonicity of rounded answers. For the first decisive level \(T_e\) we obtain \(\Pr(T_e>j)\le6\cdot2^{-j}\), hence \(\mathbb E 2^{T_e/2}\le16\) by summing the tail.

Greedily color the tested edges in \(s=2\Delta\) matchings. Within each matching the \(T_e\) are independent. Let \(m\) be the number of tests in the fixed list, including tests skipped by early exits. Under the original independent draws, Hölder\textquotesingle s inequality gives

\[       \mathbb E 2^{\sum_e T_e/(2s)}\le 16^{m/s}.\]

Start each test at depth zero, replaying cached prefixes and requesting only missing bits. At most \(3\sum_e T_e\) distinct bits are ever requested. After \(6s\lceil4m+\log_2(1/\xi)+1\rceil\) bits count unresolved branches as failures. Markov\textquotesingle s inequality gives absolute probability error at most \(\xi\). Enumerate the resulting binary tree, giving each leaf at depth \(j\) mass \(2^{-j}\). Since \(m=O_\Delta(l)\), even the most precise profile calls cost \(2^{O_\Delta(l)}(1/\xi)^{O_\Delta(1)}\) times a polynomial in the input length. The constants also depend on the fixed evaluation algorithm. Including the tree changes only the fixed exponents. For absolute coefficient error \(\zeta\) take \(\xi=\zeta(\sigma/2)^{|A|}\) to pay for all signs and mass ratios. No small joint probability is used as a denominator.

\subsection{Error after logarithms}\label{error-after-logarithms}

For every nonempty connected \(U\) in the label graph with \(|U|\le K\), sum \((-1)^{|U|-|S|}\log P_S\) over \(S\subseteq U\). Summing these expressions recovers the series for \(\log Z\) through degree \(K\). Give each label its own variable before setting them all equal to \(z\). A monomial with support \(T\) contributes to the sum for \(U\) with multiplier \(\sum_{T\subseteq S\subseteq U}(-1)^{|U|-|S|}\), equal to one for \(T=U\) and zero otherwise. Disconnected supports vanish since the logarithm of a product on disjoint components is a sum. Degree \(j\) uses at most \(j\) labels. There are \(n\,2^{O_\Delta(K)}\) evaluations by tree walks and subset enumeration.

This cancellation applies to the exact polynomials. We retain the connected sets first and approximate their summands individually. The rounded coefficients need not factor.

Round each \(c_A\), consistently and keeping \(c_\varnothing=1\), to absolute error at most \(\zeta\). On \(|z|\le r_0\) this changes each needed polynomial by at most \(2^K\zeta\). For \(4^K\zeta\le1/2\) the log error there is at most \(2\cdot4^K\zeta\) on the branch from zero. Cauchy\textquotesingle s estimate bounds the error of each coefficient through \(K\) by \(2(4/r_0)^K\zeta\). This avoids multiplying a precision cost by itself \(K\) times.

We construct a rational polynomial for interpolation. Truncate \(-\log(1-bz)\) for \(b=1-2^{-\lceil100/\delta\rceil}\) to uniform error \(1/10\) on \(|z|\le r=(1+1/b)/2\) by a geometric tail. Divide the truncation by its value at one to get \(\psi\). The real part before truncation lies between \(-\log2\) and \(\log(2/(1-b))\) and the imaginary part is bounded by \(\pi/2\). Thus \(\psi\) maps the disk within \(\delta\) of \([0,1]\), fixes zero and one, and has nonnegative coefficients summing to one. Factoring \(Z(\psi(z))\) over its roots bounds the log tail at one by \(N\deg(\psi)r^{-K}/(r-1)\). Choose \(K=O(\log(n/\varepsilon))\) to make this below \(\varepsilon/8\). The branch of the logarithm from zero is real on the interval because the polynomial is positive there. Each power \(\psi^j\) contributes at most one in coefficient sum, even after truncation. Therefore choose \(\zeta\) so the preceding coefficient bound times \(K\) times the actual number of signed summands is below \(\varepsilon/8\). A dyadic precision with \(\log(1/\zeta)=O(\log(n/\varepsilon))\) suffices.

Round to a common dyadic denominator at this precision after using half the tolerance for integration. In formal logs the \(K\)th power of the denominator times \(K!\) suffices, and composition adds at most the \(K\)th power of a fixed common denominator. Expanding the logs bounds numerator bit lengths polynomially since the input coefficients are bounded by \((1+1/\sigma)^{O(K)}\). At one, \(Z\) lies between \((1-a/8)^{|E|}\) by restricting to the low box and \((1+1/\sigma)^n\) by dropping all edges. Thus the log estimate has magnitude \(O(n+1)\). Scale to \([-1/2,1/2]\) by dividing by a power of two \(M=O(n+1)\), truncate the exponential to absolute error \(\varepsilon/(32M)\) by the factorial tail, raise to \(M\) and multiply by the exact low masses. This adds log error at most \(\varepsilon/8\), well within the relative budget. For a dyadic output round the positive rational to relative error at most \(\varepsilon/16\) by retaining enough leading bits. This proves the integration theorem.\end{namedproof}

\begin{namedproof}{Theorem}{volume}{Proof}

For the volume theorem, first clip each cap to its smallest incident threshold, leaving isolated vertices alone. The endpoint is then 1-Lipschitz on each edge, with both axes feasible. The stability theorem applies with \(p=2\Delta\), \(d_i=1\), \(t_0=\tau\) and \(\lambda=1-1/(4\Delta)\) as checked above. Applying the integration theorem to the clipped linear constraints with unit densities proves the volume theorem. All constants are effective and may be extremely large.\end{namedproof}

\section{Many inequalities on one edge}\label{sec:3}

Why does the degree count neighbors rather than inequalities? Fix the two endpoints of an edge. If each extra variable occurs in just one row, the remaining volumes multiply. The resulting function of the endpoint sum can be very steep. We need a lower bound near zero and a way to evaluate it, but no bound on its slope.

\begin{statementblock}{Corollary}{private}{Private coordinates on the edges}

For each edge allow any number of rows

\[       x_i+x_j+\sum_{k=1}^{m_r}a_{rk}u_{rk}\le h_r,
       \quad 0\le u_{rk}\le1,\]

where each \(u_{rk}\) occurs in just one row and all coefficients \(a_{rk}\) are positive rationals. The thresholds \(h_r\) are rational. Rows with no private variable are allowed. The core graph has fixed maximum degree and the same caps as in the volume theorem. Suppose for every row that \(h_r\ge 2t_0+\sum_k a_{rk}\) for a fixed rational \(0<t_0\le1\). There is a deterministic relative volume FPTAS. The polynomial exponent is independent of the number and lengths of the rows.

\end{statementblock}

\begin{namedproof}{Corollary}{private}{Proof}

Integrate each private box at a fixed sum \(s=x_i+x_j\). Its remaining fraction is the probability that a sum of independent uniforms on \([0,a_{rk}]\) is at most \(h_r-s\). This function equals one through \(2t_0\) and decreases thereafter. It is log-concave: convex combinations of two feasible boxes cut by the row lie in the cut at the interpolated sum. The Brunn-\/-Minkowski inequality and the arithmetic-geometric mean inequality give the assertion. An empty sum gives a hard cutoff. Multiplying the fractions on one edge preserves all the required properties.

For a nonempty row put \(A=\max_k a_{rk}\). Conditioning on all summands except one of width \(A\) bounds the probability of any interval of length \(v\) by \(v/A\). For additive error \(\xi\) round each summand down to a multiple of \(A\xi/m_r\). A decision can change only within \(A\xi\) above its threshold. The discrete sum has at most \(1+m_r^2/\xi\) possible indices. Convolve the rational cell probabilities exactly, using one common denominator per summand and their product for the sum. The bit lengths are polynomial, even for exponentially unequal widths. Dividing the error budget among the rows and telescoping the product gives the required additive evaluation. Apply the integration theorem with \(c=1\).

For example, one edge with \(k\) private uniforms of width \(1/k\) and \(h_r=3/2\) has a transition near \(s=1\). It approaches a hard cutoff as \(k\) grows. The proof never bounds the slope of that transition. It uses only the direction of the change and the amount of mass on the low square.\end{namedproof}

\section{Several global budgets on the same graph}\label{sec:4}

Each edge in the preceding construction had its own private coordinates. Now one inequality can touch every vertex, and two such inequalities can share all their graph variables. The extra coordinates must still be private to their own inequality. We first isolate the property of a graph that makes the calculation possible.

\begin{statementblock}{Theorem}{budgets}{Overlapping global budgets}

Let \(B\subset\mathbb R_+^n\) be a full-dimensional bounded rational polytope closed under coordinate decreases within the orthant, with \(O(n)\) inequalities. Suppose there is a deterministic relative FPTAS for

\[                  \int_B e^{-a^\top x}\,dx\]

for any nonnegative rational \(a\), polynomial in its \textbf{bit length} and inverse tolerance. Fix \(c>0\). Impose \(q\ge1\) further inequalities with nonnegative rational linear forms \(S_j\) and disjoint new nonnegative coordinates

\[               S_j(x)+\sum_{l=1}^{p_j}u_{jl}\le1,\qquad
               p_j\ge cn,\quad p_j\ge1 .                         \tag{B1}\]

Write \(L\) for the binary input length, counting all private variables explicitly and including the rational relative tolerance \(0<\varepsilon\le1/2\). The deterministic bit cost is \(2^{O_c(q)}\operatorname{poly}_c(L,1/\varepsilon)\), including arbitrary overlaps among the \(S_j\). In particular \(q=O(\log(2+L))\) gives an FPTAS. There is no upper bound on the coefficients or on the explicitly supplied \(p_j\). A general positive budget and positive private coefficients reduce to (B1) by division and scaling, restoring the product Jacobian.

The graph polytope of the volume theorem satisfies this hypothesis, also after reducing any positive vertex caps.

\prooflink{budgets}{Completion}\end{statementblock}

The private coordinates supply actual smoothing. Inserting them into a different problem would change its volume. We seek

\[        I=\int_B\prod_j(1-S_j(x))_+^{p_j}\,dx\]

and return \(I/\prod_j p_j!\). A single row may kill almost the whole body. Expanding the powers before moving the mean need not preserve any useful digits.

\subsection{A single saddle for all the rows}\label{a-single-saddle-for-all-the-rows}

First take one budget \(S\), with \(p\) private coordinates. Suppose we can already integrate \(e^{-tS}\) for any \(t>0\). What remains after removing this factor from \((1-S)_+^p\)? For \(S<1\) the log of the residual is

\[             tS+p\log(1-S),\qquad
             \frac{d}{dS}\big(tS+p\log(1-S)\big)=t-\frac{p}{1-S}.\]

For \(t\ge p\) the peak on \(0\le S<1\) is at \(tS=t-p\). We want this peak near the mean under the new density. Thus we seek \(t\) with \(\mathbb E_t(tS)=t-p\). For several budgets every mean depends on every parameter. The key is that all these equations are the gradient of a single function after rescaling. We will divide each residual by its peak in (B4).

Write \(Z(t)=\int_B\exp(-\sum t_j S_j)\,dx\) and use its normalized law for expectations. For \(t>0\) and \(V_j=t_j S_j\),

\[ \operatorname{Cov}_t V\preceq\operatorname{diag}(\mathbb E_t V_j),
                  \quad \sum_j\mathbb E_t V_j\le n.              \tag{B2}\]

Indeed \(\log Z(e^\theta)\) is concave. Set \(x_i=e^{v_i}\). The logarithmic image of \(B\) is convex by downward closure and the arithmetic-geometric mean inequality. The log integrand including Jacobian is linear minus a nonnegative sum of exponentials of affine forms in \((v,\theta)\). Integrate in \(v\) by log concavity of marginals and differentiate twice. For the second bound use monotonicity of \(r^n Z(rt)\) in \(r>0\) by substitution on \(rB\).

Put \(P=\operatorname{diag}(p_j)\) and write \(t=p+P^{1/2}z\). Minimize

\[        \Psi(z)=\sum_j(t_j-p_j\log t_j)+\log Z(t)\]

on \(p_j\le t_j\le p_j+n\). This is convex and the partial derivatives in \(t\) are nonpositive on the respective lower sides and nonnegative on the upper sides by (B2). Hence at the minimum the full gradient vanishes. In these scaled variables the Hessian lies between \((1+1/c)^{-2}I\) and \((1+1/c)I\) by (B2). Find rational \(t\) with

\[            Y_j=(V_j+p_j-t_j)/\sqrt{p_j},\qquad
            \|\mathbb E_t Y\|\le1 .\]

Indeed the mean is minus the scaled gradient times the diagonal \(t_j/p_j\). For explicit arithmetic one can instead descend directly in \(t\). With \(N=1+n+\sum p_j\), the unscaled Hessian lies between \(N^{-2}I\) and \((1+n)I\). Projected gradient with step \(1/(1+n)\) contracts distance by a factor at most \(1-N^{-2}/(1+n)\) by the integrated Hessian and nonexpansion. Distance \(N^{-5}\) suffices. One-sided differences of step \(N^{-16}\) with log errors at most \(N^{-34}\) give gradient errors below \(N^{-12}\) in norm for large \(N\). Round each iterate to error \(N^{-14}\) and project to the rational box. Polynomially many steps suffice. Fixed small sizes can use the direct calculation below.

Now \(\mathbb E_t|Y|^2\le1+1/c\) by (B2). For complex \(z\) with \(\|z\|\le\sqrt{p_{\min}}/2\),

\[          |\mathbb E_t e^{z^\top Y}|\le\exp(\|z\|+2\|z\|^2/c).
                                                                    \tag{B3}\]

Take real parts in the exponent. Along the tilt segment the parameters change by factors in \([1/2,3/2]\), so the second derivative of the log moment generating function is at most \(4\|z\|^2/c\) by (B2).

Put \(K_p(y)=e^{\sqrt p\,y}(1-y/\sqrt p)_+^p\). Exactly

\[ I=Z(t)\prod_j e^{t_j-p_j}(p_j/t_j)^{p_j}\,
                  \mathbb E_t\prod_j K_{p_j}(Y_j).                \tag{B4}\]

The expectation is at most one. When \(p_{\min}\ge 8(1+1/c)\) it is at least \(\alpha_c=\frac12\exp(-2(1+1/c))\). With probability at least half, \(|Y|^2\le2(1+1/c)\), where \(\log(1-v)\ge-v-v^2\) applies to every factor. Only additive accuracy of order \(\alpha_c\varepsilon\) remains.

\section{Recovering a Fourier integral using only real fields}\label{sec:5}

Set \(h=q+\lceil\log_2(2/\varepsilon)\rceil\). First assume \(p_{\min}\ge C_c h\) for a sufficiently large fixed constant. With the negative sign in the Fourier transform,

\[ \widehat K_p(u)=
     \frac{e^p\sqrt p\,p!}{p^{p+1}}
         e^{-iu\sqrt p}(1-iu/\sqrt p)^{-p-1}.\]

This follows by setting \(v=1-y/\sqrt p\) in the integral. By Fourier inversion and absolute integrability, the expectation in (B4) is the integral over real \(u\) of

\[ F(u)=(2\pi)^{-q}\mathbb E_t e^{iu^\top Y}
                         \prod_j\widehat K_{p_j}(u_j).\]

Only the restriction \(F(iv)\) to imaginary arguments will need numerical evaluation.

The prefactor of each transform is bounded by an absolute constant by Stirling\textquotesingle s bounds. Its remaining modulus on the real line is \((1+u^2/p)^{-(p+1)/2}\). Up to \(\sqrt p\) it is at most \(e^{-u^2/4}\). Beyond that point use \(1+v^2\ge2v\) for \(v\ge1\) and integrate the resulting power to bound the tail by \(C e^{-c_1p}\) for \(p\ge4\). Hence outside a ball of integer radius \(R=\lceil A_c\sqrt h\rceil\) the integral of \(|F|\) is at most

\[             C_2^q(e^{-R^2/8}+q e^{-c_1p_{\min}}).\]

Choose \(A_c\) and then \(C_c\) so this is below \(\alpha_c\varepsilon/64\).

On the complex ball of radius \(16R\) the function is analytic and bounded by \(e^{O_c(h)}\), increasing \(C_c\) so \(16R\le\sqrt{p_{\min}}/2\). Indeed (B3) controls the expectation. In the transform the linear terms cancel except for \(iu/\sqrt p\) and the remaining log series costs \(O(|u|^2)\) per coordinate. For real \(v\) in the radius \(R\) ball, the required \(F(iv)\) uses \(Z(t')/Z(t)\) with \(t'_j=t_j(1+v_j/\sqrt{p_j})\) and explicit real scalars. In particular all fields remain nonnegative. Evaluate positive factors in logs. Their individual log sizes are polynomial in input length. For the integral this follows by restricting to a small cube at zero, using rational bit bounds on the coefficients and an interior point, then using a bounding box for the upper bound. Positive arguments \(t'\) can be rounded with log error at most \(e^{-C h}/n\) for any required constant \(C\), since (B2) bounds the change in log integral by \(n\) times the maximum change in log parameters. Ordinary rational arithmetic with polynomial guard bits suffices for the displayed elementary functions by range reduction and power series.

\subsection{Avoid a tensor grid}\label{avoid-a-tensor-grid}

A separate grid in each budget would raise the one-dimensional cost to the number of budgets. The saving comes from a single total degree shared by all coordinates. We integrate \(F(u)\) at real frequencies \(u\). Our oracle instead gives \(F(iv)\) for real \(v\), since the imaginary frequency turns the complex exponential into a real weight.

Here are details ensuring the cost is exponential in \(h\), not \(h\log h\). Let \(H_l\) be the homogeneous Taylor terms of \(v\mapsto F(iv)\). Then \(F(u)=\sum_l(-i)^l H_l(u)\). On the radius \(R\) ball the tail after \(D=O_c(h)\) terms costs at most \(e^{O_c(h)}16^{-D}\) by the one-variable Cauchy estimate on rays. The ball volume is at most \((C R/\sqrt q)^q=e^{O_c(h)}\). Take \(D\) large enough that the integrated tail costs at most \(\alpha_c\varepsilon/64\).

At any real \(v\) in the ball recover each \(H_l(v)\) through \(D\) to absolute error \(e^{-B h}\) for any fixed \(B\). Interpolate \(F(i t v)\) at \(M+1\) equally spaced nodes in \([-1,1]\), \(M\ge D\) a sufficiently large constant times \(h\). For each coefficient the absolute sum of interpolation weights is at most \((2e)^M\). Indeed the numerator of the \(j\)th Lagrange polynomial has coefficient sum in absolute value at most \(2^M\), and the absolute denominator is \((2/M)^M j!(M-j)!\). Compare with the Taylor polynomial through \(M\), whose pointwise remainder is at most \(e^{O_c(h)}16^{-M}\). Taking oracle and scalar errors \(e^{-O_{B,c}(h)}\) with a sufficiently large constant gives the assertion.

For example, let \(H_2(v_1,v_2)=a v_1^2+b v_1v_2+c v_2^2\). The second difference along the first axis isolates a coefficient that survives integration.

\[ H_2(2s,0)-2H_2(s,0)+H_2(0,0)=2as^2.\]

Divide by \(2s^2\) to get \(a\). The coefficient of \(u_1^2\) in \(F(u)\) is then \(-a\) since \((-i)^2=-1\). Choosing \(s=R/2\) keeps all three evaluations in the ball.

For \(|\gamma|=l>0\) take positive steps \(s_j=R/\sqrt{l\gamma_j}\) on its nonzero coordinates. The forward difference of orders \(\gamma_j\) at zero, divided by \(\prod_j\gamma_j! s_j^{\gamma_j}\), gives the coefficient of \(v^\gamma\) in \(H_l\). Every stencil point lies in the ball and there are at most \(2^l\) calls. On that ball the error in the resulting monomial is at most

\[ e^{-B h}2^l\prod_{\gamma_j>0}
        \frac{(\sqrt{l\gamma_j}|u_j|/R)^{\gamma_j}}{\gamma_j!}
       \le e^{-B h}(2e)^l .\]

Use the factorial lower bound and weighted arithmetic-geometric means on \(l u_j^2/(\gamma_j R^2)\). The constant term is direct. There are \(\binom{q+D}D\le2^{q+D}\) monomials. Integrate odd powers as zero and use

\[ \int_{|u|\le R}u^{2a}\,du
   =R^{q+2|a|}\frac{\prod_j\Gamma(a_j+1/2)}
                        {\Gamma(1+|a|+q/2)}\]

by polar coordinates in the Gaussian integral. Choose \(B\) after \(D\) to cover the ball volume and sum, then \(M\) after \(B\). All coefficients, reciprocal steps and moments have absolute values at most \(2^{O_c(h\log(2h))}\), so polynomial guard bits suffice. Equivalently round the steps down within a factor two to dyadics, replacing \(2e\) by \(4e\). The oracle needs only \(e^{O_c(h)}\) inverse tolerance. Combining the errors and evaluating (B4) with extra relative error at most \(\varepsilon/8\) gives the required result in this range.

\section{High accuracy and a graph application}\label{sec:6}

If \(p_{\min}< C_c h\), then \(n=O_c(h)\). Enumerating all powers up to \(p_j\) separately could still be too expensive. Work in the original \(n\) coordinates, intersect with \(S_j\le1\) and put \(W=\sum p_j S_j\). Add the single cut \(W\le T\) for an integer \(T=O(h+n)\) with \(2^n e^{-T/2}\le\varepsilon/16\). The lost fraction is at most this bound. Indeed mapping \(x\) to \(x/2\) stays in the clipped-by-\(S\) body and raises the integrand by a factor at least \(\exp(W/2)\).

On the retained body approximate \(\prod(1-S_j)^{p_j}\) by the polynomial through \textbf{total} degree \(D'=O(T+h)\) from expanding \(\prod(1-z S_j)^{p_j}\) at \(z=0\) and setting \(z=1\). On \(|z|=2\) the modulus is at most \(e^{2T}\), so the error is at most \(e^{2T}2^{-D'}\). The integral \(I\) is at least \(2^{-n}e^{-T}\) times the retained volume, by the same halving and \(\log(1-s/2)\ge-s\) for \(0\le s\le1\). Choose the degree to make relative error at most \(\varepsilon/16\).

Expand in the \(n\) original variables. There are \(2^{O_c(h)}\) monomials and at most that many faces since there are \(O(n+q)\) rows. Enumerate faces by tight subsets and LP, identifying duplicates by the full tight list. Compute all moments once per face in affine dimension order. In rational affine coordinates on an \(r\)-face coning each facet to a rational relative interior point \(b\) integrates \(x^\gamma\) by substituting \((1-t)b+t x\) with \(x\) on the facet and \(0\le t\le1\). The coordinate Jacobian is \(t^{r-1}\) times a constant rational absolute determinant, using the facet basis and displacement to \(b\). Integrate \(t\) by the beta formula, using only moments of degrees at most \(|\gamma|\) on the facet. Use evaluation at vertices and ambient coordinates at the top. All bases and centers have polynomial bit length by minors and LP. Even a common denominator formed from all local denominators to the maximum path multiplicity has \(2^{O_c(h)}\operatorname{poly}(L)\) bits. In detail each path multiplies at most \(n+1\) transition coefficients with polynomial bit length after local clearing of powers and factorials, and there are at most \(2^{O_c(h)}\) choices per step. Thus numerator lengths also fit and exact rational summation gives the claimed cost. This completes the reduction for every accuracy.

\subsection{Obtain the real oracle}\label{obtain-the-real-oracle}

\begin{namedproof}{Theorem}{budgets}{Completion of the proof}

Take the graph polytope with arbitrary positive coordinate caps at most one, bounded maximum degree and the fixed positive threshold floor of the hard graph theorem. There are \(O(n)\) rows. To impose \(e^{-a x}\) on an interval \([0,b]\) with \(a>0\), replace it by \(\exp(-\min(a x,T))\) with \(T\) an integer satisfying

\[                  4(1+ab)e^{-T}\le \xi/(16n)\]

for desired relative error \(\xi\). With the other coordinates fixed the feasible interval is \([0,b']\) for \(b'\le b\). When clipping matters the old integral is at least \((1-e^{-T})/a\) and the increase at most \(b e^{-T}\). Take \(T\ge1\). Integrate one replacement at a time. Approximate the clipped weight by a positive nonincreasing rational step function using mesh at most \(\xi/(64n)\) in \(\min(a x,T)\) and relative height errors at most \(\xi/(64n)\), taking running minima to preserve order. Zero fields use unit density. The lists have polynomial length because \(T\) grows with the bit length of \(ab\). The pointwise errors and clipping ratios multiply to within \(e^{\pm\xi/8}\). Apply the integration theorem for step densities with relative tolerance \(\xi/4\) and round within \(\xi/8\). This proves the global budget theorem for graph polytopes.\end{namedproof}

For an example with no explicit simplex in the input, set \(z_0=z_n=0\) and impose \(x_i+z_i-z_{i-1}\le c_i\) with \(c_i>0\) on such a graph block with \(n\ge2\). The \(n-1\) intermediate \(z_i\) are unrestricted real variables. The first \(n-1\) slacks have unit absolute Jacobian and the last slack fixes their total allowance. Integrating the \(z\) variables leaves \((\sum c_i-\sum x_i)_+^{n-1}/(n-1)!\). This is (B1) after scaling by \(\sum c_i\), with \(p=n-1\ge n/2\) for \(n\ge2\). Multiple chains can share the graph variables and use different nonnegative linear coefficients. The calculation tolerates an exponentially small fraction on the original graph. Additional caps on the original graph coordinates preserve the class, so for \(q=O(\log(2+L))\) the algorithm also answers joint upper bounds on those coordinates.

For a single dense row, the weaker sufficient bound \(\operatorname{Var}(tS)\le n\) holds without downward closure if \(0\in B\) and \(S\ge0\) there. Indeed \(t^n Z(t)\) is log concave by integrating \(e^{-S(y)}\) on \(y\in tB\), which gives that bound. Monotonicity still gives \(\mathbb E(tS)\le n\). The real oracle is still required. Even for one row with a small power the proof may require a frequency range with exponential continuation cost. The unpadded case remains open for this method.